%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs,graphicx,xcolor}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage{fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{10364F}
\definecolor{sea}{HTML}{036F69}
\definecolor{rust}{HTML}{B04B2E}
\definecolor{pale}{HTML}{D5E4E8}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Adam Guetz}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\op}{\mathrm{op}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\author{Adam Guetz\\ \small Learned Response Labs}
\date{December 21, 2026}

\newcommand{\shortname}{Adaptive precision and stopping}
\hypersetup{pdftitle={Adaptive Precision and Stopping for Network Growth Decisions}}
\title{\color{ink}\bfseries Adaptive Precision and Stopping\\for Network Growth Decisions}
\input{curves}
\begin{document}
\maketitle
\begin{abstract}
A noisy velocity reading can isolate one link in a hidden network. How
should an observer distribute repetitions among links to decide how the
network grew? We study two fixed laws of weak template copying on one
randomly relabeled graph. Under a hard cap at high precision, feedback from other links
multiplies the leading gap to full-graph success under local stopping
by $e^{-\gamma}/2$. A single revision of relative precision after a pilot
attains the bound against arbitrary adaptive choices. At target gap $e^{-x}$
the same procedure can attain a mean price growing as $(\log x)/2$ and
a maximum growing as $x/2$. For all price quantiles above a fixed positive percentile,
including the hard cap, the least common allowance above their
individual optima converges to a universal constant between
$0.3739119$ and $0.3747837$. We give a proof candidate
conditional on a shuffled-graph likelihood expansion. Graph size tends to
infinity before precision increases.
\end{abstract}

\section{Which links merit another measurement?}
Suppose a growing network chooses examples to copy. One rule decides once per arrival
whether to share an example. Another lets each new link decide whether
to share. These rules can agree on the probability of sharing in pairs.
An observer can distinguish them by estimating how often larger groups
share. A noisy reading of a single link is useful to the extent that it
changes the evidence from all the groups containing it.

There are three decisions. How accurately should each link be measured?
When is the evidence strong enough to end the entire test? How often can
the test run past a promised budget? Their answers differ even when every
reading uses exactly the same instrument. In a high-precision test, earlier
readings of a link tell us how uncertain its sign remains. Earlier readings
of \emph{other} links tell us the price of making a mistake about that
sign. At the level of the whole graph a few close calls account for most
of the difference between mean and maximum budget.

The term \emph{price} will mean a normalized count of readings. A deadline
is a price the procedure can exceed with a specified probability. We compare
with the best decision available from the entire graph. This benchmark
leaves irreducible uncertainty about the mechanism even with perfect link
measurements.

\input{model}
\input{clock}
\input{residual}
\input{allocation}
\input{mean}
\input{deadlines}

\input{universal}
\input{discussion}
\appendix
\input{enclosure}

\input{references}
\end{document}

%% file: curves.tex
\newcommand{\curvenarrow}{%
  (0.000000,-0.482020) (0.031250,-0.482020) (0.062500,-0.482020) (0.093750,-0.482020) (0.125000,-0.482020)
  (0.156250,-0.482020) (0.187500,-0.482020) (0.218750,-0.482020) (0.250000,-0.482020) (0.281250,-0.482020)
  (0.312500,-0.482020) (0.343750,-0.482020) (0.375000,-0.482020) (0.406250,-0.482020) (0.437500,-0.482020)
  (0.468750,-0.482020) (0.472367,-0.482020) (0.500000,-0.425167) (0.531250,-0.364542) (0.562500,-0.307384)
  (0.593750,-0.253317) (0.625000,-0.202023) (0.656250,-0.153233) (0.687500,-0.106713) (0.718750,-0.062261)
  (0.750000,-0.019702) (0.781250,0.021120) (0.812500,0.060341) (0.843750,0.098081) (0.875000,0.134449)
  (0.906250,0.169540) (0.937500,0.203442) (0.968750,0.236232) (1.000000,0.267980) (1.031250,0.298752)
  (1.062500,0.328605) (1.093750,0.357592) (1.125000,0.385763) (1.156250,0.413162) (1.187500,0.439831)
  (1.218750,0.465806) (1.250000,0.491124) (1.281250,0.515816) (1.312500,0.539914) (1.343750,0.563444)
  (1.375000,0.586434) (1.406250,0.608907) (1.437500,0.630886) (1.468750,0.652392) (1.500000,0.673445)
  (1.531250,0.694065) (1.562500,0.714267) (1.593750,0.734070) (1.625000,0.753488) (1.656250,0.772536)
  (1.687500,0.791228) (1.718750,0.809578) (1.750000,0.827596) (1.781250,0.845296) (1.812500,0.862687)
  (1.843750,0.879782) (1.875000,0.896589) (1.906250,0.913118) (1.937500,0.929379) (1.968750,0.945379)
  (2.000000,0.961127) (2.031250,0.976632) (2.062500,0.991899) (2.093750,1.006937) (2.117000,1.017980)
  (2.125000,1.017980) (2.156250,1.017980) (2.187500,1.017980) (2.218750,1.017980) (2.250000,1.017980)
  (2.281250,1.017980) (2.312500,1.017980) (2.343750,1.017980) (2.375000,1.017980) (2.406250,1.017980)
  (2.437500,1.017980) (2.468750,1.017980) (2.500000,1.017980) (2.531250,1.017980) (2.562500,1.017980)
  (2.593750,1.017980) (2.625000,1.017980) (2.656250,1.017980) (2.687500,1.017980) (2.718750,1.017980)
  (2.750000,1.017980) (2.781250,1.017980) (2.812500,1.017980) (2.843750,1.017980) (2.875000,1.017980)
  (2.906250,1.017980) (2.937500,1.017980) (2.968750,1.017980) (3.000000,1.017980)
}
\newcommand{\curvewide}{%
  (0.000000,-1.472691) (0.031250,-1.472691) (0.062500,-1.472691) (0.093750,-1.472691) (0.125000,-1.472691)
  (0.135335,-1.472691) (0.156250,-1.328989) (0.187500,-1.146667) (0.218750,-0.992517) (0.250000,-0.858985)
  (0.281250,-0.741202) (0.312500,-0.635842) (0.343750,-0.540531) (0.375000,-0.453520) (0.406250,-0.373477)
  (0.437500,-0.299369) (0.468750,-0.230377) (0.500000,-0.165838) (0.531250,-0.105213) (0.562500,-0.048055)
  (0.593750,0.006012) (0.625000,0.057306) (0.656250,0.106096) (0.687500,0.152616) (0.718750,0.197067)
  (0.750000,0.239627) (0.781250,0.280449) (0.812500,0.319670) (0.843750,0.357410) (0.875000,0.393778)
  (0.906250,0.428869) (0.937500,0.462771) (0.968750,0.495560) (1.000000,0.527309) (1.031250,0.558081)
  (1.062500,0.587934) (1.093750,0.616921) (1.125000,0.645092) (1.156250,0.672491) (1.187500,0.699159)
  (1.218750,0.725135) (1.250000,0.750453) (1.281250,0.775145) (1.312500,0.799243) (1.343750,0.822773)
  (1.375000,0.845763) (1.406250,0.868236) (1.437500,0.890215) (1.468750,0.911721) (1.500000,0.932774)
  (1.531250,0.953394) (1.562500,0.973596) (1.593750,0.993399) (1.625000,1.012817) (1.656250,1.031865)
  (1.687500,1.050557) (1.718750,1.068906) (1.750000,1.086925) (1.781250,1.104625) (1.812500,1.122016)
  (1.843750,1.139111) (1.875000,1.155918) (1.906250,1.172447) (1.937500,1.188708) (1.968750,1.204708)
  (2.000000,1.220456) (2.031250,1.235961) (2.062500,1.251228) (2.093750,1.266266) (2.125000,1.281081)
  (2.156250,1.295680) (2.187500,1.310069) (2.218750,1.324253) (2.250000,1.338239) (2.281250,1.352033)
  (2.312500,1.365638) (2.343750,1.379061) (2.375000,1.392307) (2.406250,1.405379) (2.437500,1.418282)
  (2.468750,1.431021) (2.500000,1.443600) (2.531250,1.456022) (2.562500,1.468293) (2.593750,1.480414)
  (2.625000,1.492390) (2.656250,1.504225) (2.687500,1.515921) (2.718750,1.527481) (2.750000,1.538910)
  (2.781250,1.550210) (2.812500,1.561383) (2.843750,1.572433) (2.875000,1.583362) (2.906250,1.594173)
  (2.937500,1.604868) (2.968750,1.615450) (3.000000,1.625921)
}
\newcommand{\curvesmall}{%
  (0.000000,0.000000) (0.041667,0.004885) (0.083333,0.010155) (0.125000,0.015769) (0.166667,0.021692)
  (0.208333,0.027897) (0.250000,0.034357) (0.291667,0.041050) (0.333333,0.047954) (0.375000,0.055053)
  (0.416667,0.062327) (0.458333,0.069762) (0.500000,0.077344) (0.541667,0.085058) (0.583333,0.092892)
  (0.625000,0.100834) (0.666667,0.108874) (0.708333,0.117001) (0.750000,0.125207) (0.791667,0.133481)
  (0.833333,0.141816) (0.875000,0.150205) (0.916667,0.158639) (0.958333,0.167112) (1.000000,0.175618)
  (1.041667,0.184151) (1.083333,0.192706) (1.125000,0.201277) (1.166667,0.209859) (1.208333,0.218448)
  (1.250000,0.227041) (1.291667,0.235632) (1.333333,0.244218) (1.375000,0.252797) (1.416667,0.261364)
  (1.458333,0.269918) (1.500000,0.278455) (1.541667,0.286972) (1.583333,0.295469) (1.625000,0.303941)
  (1.666667,0.312388) (1.708333,0.320808) (1.750000,0.329198) (1.791667,0.337558) (1.833333,0.345886)
  (1.875000,0.354181) (1.916667,0.362441) (1.958333,0.370666) (2.000000,0.378854)
}
\newcommand{\curvemedium}{%
  (0.000000,0.000000) (0.041667,0.014186) (0.083333,0.028418) (0.125000,0.042670) (0.166667,0.056920)
  (0.208333,0.071148) (0.250000,0.085336) (0.291667,0.099471) (0.333333,0.113538) (0.375000,0.127528)
  (0.416667,0.141430) (0.458333,0.155236) (0.500000,0.168940) (0.541667,0.182536) (0.583333,0.196019)
  (0.625000,0.209384) (0.666667,0.222630) (0.708333,0.235752) (0.750000,0.248749) (0.791667,0.261620)
  (0.833333,0.274364) (0.875000,0.286979) (0.916667,0.299466) (0.958333,0.311824) (1.000000,0.324054)
  (1.041667,0.336157) (1.083333,0.348131) (1.125000,0.359980) (1.166667,0.371702) (1.208333,0.383301)
  (1.250000,0.394776) (1.291667,0.406129) (1.333333,0.417361) (1.375000,0.428474) (1.416667,0.439469)
  (1.458333,0.450348) (1.500000,0.461112) (1.541667,0.471763) (1.583333,0.482303) (1.625000,0.492732)
  (1.666667,0.503053) (1.708333,0.513267) (1.750000,0.523376) (1.791667,0.533381) (1.833333,0.543284)
  (1.875000,0.553087) (1.916667,0.562791) (1.958333,0.572397) (2.000000,0.581908)
}
\newcommand{\curvelarge}{%
  (0.000000,0.000000) (0.041667,0.025981) (0.083333,0.051101) (0.125000,0.075416) (0.166667,0.098977)
  (0.208333,0.121830) (0.250000,0.144016) (0.291667,0.165574) (0.333333,0.186538) (0.375000,0.206941)
  (0.416667,0.226811) (0.458333,0.246178) (0.500000,0.265065) (0.541667,0.283496) (0.583333,0.301492)
  (0.625000,0.319075) (0.666667,0.336262) (0.708333,0.353071) (0.750000,0.369520) (0.791667,0.385622)
  (0.833333,0.401393) (0.875000,0.416845) (0.916667,0.431993) (0.958333,0.446847) (1.000000,0.461419)
  (1.041667,0.475720) (1.083333,0.489760) (1.125000,0.503548) (1.166667,0.517093) (1.208333,0.530404)
  (1.250000,0.543488) (1.291667,0.556354) (1.333333,0.569009) (1.375000,0.581460) (1.416667,0.593713)
  (1.458333,0.605774) (1.500000,0.617650) (1.541667,0.629347) (1.583333,0.640869) (1.625000,0.652222)
  (1.666667,0.663411) (1.708333,0.674440) (1.750000,0.685315) (1.791667,0.696040) (1.833333,0.706618)
  (1.875000,0.717054) (1.916667,0.727351) (1.958333,0.737514) (2.000000,0.747545)
}
\newcommand{\curvefree}{%
  (0.000000,0.000000) (0.041667,0.032408) (0.083333,0.063257) (0.125000,0.092698) (0.166667,0.120861)
  (0.208333,0.147861) (0.250000,0.173795) (0.291667,0.198748) (0.333333,0.222797) (0.375000,0.246009)
  (0.416667,0.268442) (0.458333,0.290152) (0.500000,0.311185) (0.541667,0.331585) (0.583333,0.351391)
  (0.625000,0.370639) (0.666667,0.389360) (0.708333,0.407585) (0.750000,0.425341) (0.791667,0.442652)
  (0.833333,0.459542) (0.875000,0.476031) (0.916667,0.492139) (0.958333,0.507884) (1.000000,0.523283)
  (1.041667,0.538353) (1.083333,0.553106) (1.125000,0.567557) (1.166667,0.581720) (1.208333,0.595604)
  (1.250000,0.609223) (1.291667,0.622586) (1.333333,0.635703) (1.375000,0.648584) (1.416667,0.661237)
  (1.458333,0.673671) (1.500000,0.685894) (1.541667,0.697912) (1.583333,0.709734) (1.625000,0.721365)
  (1.666667,0.732812) (1.708333,0.744081) (1.750000,0.755177) (1.791667,0.766107) (1.833333,0.776875)
  (1.875000,0.787487) (1.916667,0.797946) (1.958333,0.808258) (2.000000,0.818426)
}

%% file: model.tex
\subsection{The graph and the measurement}
Start with an edge and grow a simple graph to $n$ vertices. At old size
$k$ choose one uniform old template $l$ and an independent propensity
$p\sim\Lambda$ on $[0,1]$. For each old target $i$, set $h_i=l$ with
probability $p$ and otherwise draw $h_i$ uniformly among all old vertices.
Make these choices independently given $(l,p)$. Given the choices, add
the links independently with probabilities
\[
 (1-c/\sqrt n)/2+(c/\sqrt n)A_{ih_i},\qquad A_{ii}=0,
\]
using the old adjacency matrix. Draw new variables at every arrival and
uniformly relabel the final graph. The two simple hypotheses $P,Q$ use
different laws $\Lambda_P,\Lambda_Q$ at the same fixed $c>0$, with equal
priors. For example,
\[
 \Lambda_P=(1-\phi^2)\delta_0+\phi^2\delta_1,\qquad
 \Lambda_Q=\delta_\phi,\qquad 0<\phi<1 .
\]
For two targets, the probability of both opting in is $\phi^2$ for either
law. For three it is $\phi^2$ versus $\phi^3$. We price the decision for
a specified pair of laws. We write $\delta$ without a subscript for a probability gap.

At each reading choose an unordered pair $e=\{i,j\}$ and observe
\[
 Y=A_{ij}/n+\sigma G,\qquad G\sim N(0,1).
\]
The noise is fresh and independent and $\sigma>0$ is fixed and known.
For oscillators with $\dot\theta_i=n^{-1}\sum_j A_{ij}\sin(\theta_j-\theta_i)$
this is a noisy initial velocity at $i$ with $j$ a quarter turn ahead
of the aligned population. The same clean graph persists. There are no
free graph summaries or other measurements. Choices, stopping and the
verdict can use the whole past and independent randomization.

Write $X_e=2A_{ij}-1$, $M=\binom n2$, $\Delta_n=1/(4\sigma^2 n^2)$.
Multiplying $Y-1/(2n)$ by $1/(2n\sigma^2)$ gives a half log likelihood
increment $X_e\Delta_n+\sqrt{\Delta_n}G$. The price after $N$ readings is
\[
 B_n=N\Delta_n/M .
\]
One price unit is $4\sigma^2 n^2M\sim2\sigma^2 n^4$ readings. Impose a hard
cap $b$ by rounding the count down. The cost measures observations alone.

\subsection{Signal and order of limits}
For each $j\ge1$ put $a_2=8$ and $a_j=2\cdot j!$ otherwise, and define
\[
 N_j=(n)_{j+2}/a_j,\qquad
 Z_j(X)=\frac1{\sqrt{N_j}}\sum_{S\simeq K_{2,j}}\prod_{e\in S}X_e .
\]
Here $(n)_k$ is the falling factorial. Count distinct edge sets, so each
square appears just once. Only $j\le n-2$ occur in finite graphs. For
$a=P,Q$ define
\[
 \beta_{a1}=c/\sqrt2,\qquad
 \beta_{aj}=\frac{(2+2\one_{\{j=2\}})c^j}{(j+1)\sqrt{a_j}}
                   \int p^j\dd\Lambda_a(p)\quad(j\ge2),\qquad
 d_j=\beta_{Pj}-\beta_{Qj}.
\]
Write $\varphi,\Phi$ for the standard normal density and distribution.
Our constants are
\begin{align*}
 I&=\sum_j d_j^2,\quad L=\sum_j 2j d_j^2,\quad
 S_*=\Phi(\sqrt I/2),\quad h=\varphi(\sqrt I/2)/\sqrt I,\\
 \kappa&=\exp(\E\log G^2)=e^{-\gamma}/2,\quad
 A=4\kappa L,\quad C=hA/4,\quad m_*=\E\log|N(-I/2,I)|.
\end{align*}
All are finite, with $I>0$ since equality of the moments from order two
onward determines $p^2\Lambda$ on $[0,1]$ and then $\Lambda$ by total
mass. The value of $\kappa$ follows by differentiating
$\E|G|^{2s}=2^s\Gamma(s+1/2)/\sqrt\pi$ at zero and using the gamma
duplication identity, with $\gamma$ Euler's constant. By the full-graph
input \eqref{eq:input}, $S_*$ is the limiting optimal success with exact
access to all signs.

Take $n\to\infty$ first at each fixed price or accuracy target and each
fixed finite schedule. Success is equal-prior probability of a correct
decision. Upper bounds apply to all subsequential limiting successes.
Constructions attain the stated lower limits with arbitrarily small
fixed price slack when necessary. For target gap $\delta=e^{-x}$ require
limiting lower success at least $S_*-\delta$. Use limiting upper means
and overrun probabilities for attainment. Lower price bounds hold even
along subsequences reaching the target. Only then let $b$ or $x$ tend
to infinity. Throughout, $o(1)$ in a price is additive.

\subsection{Results}
\begin{theorem}[Value of revising link precisions]\label{thm:price}
As the hard price $b$ grows, the gap between $S_*$ and the best limiting
success has the following equivalents, for either graph-size envelope.
\[
\begin{array}{ll}
\toprule
\text{Allocation of readings} & \text{Leading gap}\\
\midrule
\text{List chosen before the first reading}
  &(hL/4)\sqrt{\pi/(2b)}\,e^{-b/2}\\
\text{Local stopping at each link}
  &hL e^{-2b}\\
\text{Local stopping with one joint revision after a pilot}
  &C e^{-2b}\\
\text{Unrestricted adaptive choice and stopping}
  &C e^{-2b}\\
\bottomrule
\end{array}
\]
\end{theorem}
The first two classes may use a public random list and stop the whole
experiment at any earlier point using all the data. In the second, a
finite ordered list of opportunities is chosen beforehand. At each
opportunity the buy or skip decision uses the given opportunity index,
that link's own past and local coins. The remaining total budget enters
only through global termination. In the third, the pilot informs a single
revision of the relative precision of all links. After that, purchases
within each stage are local. The verdict and global stopping decisions
can combine evidence across links throughout.

A revision multiplies the leading gap of local stopping by
$\kappa=0.28073\ldots$. Equivalently it saves $-\tfrac12\log\kappa
=0.63518\ldots$ price units at a small common gap. The gain concerns the
remaining distance to the full decision.

\begin{theorem}[Mean and maximum]\label{thm:time}
As $x\to\infty$ the minimum mean price and minimum hard price are respectively
\[
 \tfrac12\log(2Ax)-m_*+o(1),\qquad b_H+o(1),
 \qquad b_H=\tfrac12(x+\log C).
\]
The mean lower bound holds under either law alone. One policy with a single
revision attains both means and the hard price simultaneously.
\end{theorem}

\begin{theorem}[One price allowance for all deadlines]\label{thm:all}
Fix $0<p_0<1$. For each $p\in[0,p_0]$ let $b(p)$ be the individual price
in \eqref{eq:hp}, optimal up to uniform $o(1)$ if only this overrun bound
is requested. Require \emph{one} policy reaching the target with
\[
 \limsup_{n\to\infty}\PP(B_n>b(p)+\eta)\le p
 \quad\text{for every }0<p\le p_0 ,
 \qquad B_n\le b_H+\eta\quad\text{deterministically}.
\]
The infimum common extra price tends to $\eta_*$ in \eqref{eq:star}, with
\[
                 0.3739119<\eta_*<0.3747837 .
\]
Every fixed $\eta>\eta_*$ suffices eventually, even with a single revision
and both optimal means. Every $\eta<\eta_*$ fails eventually even with
arbitrary feedback. The same constant applies under mixture probabilities
or the two separate probability bounds.
\end{theorem}
The price in Theorem~\ref{thm:all} is measured from each individual optimum.
The hard cap participates in this comparison. Theorem~\ref{thm:time} asks
for fewer simultaneous guarantees. No assertion at the exact endpoint
$\eta=\eta_*$ is needed.

\paragraph{Relation to earlier work.}
The sequential probability ratio test \cite{wald} provides the classical
setting for local binary stopping. Adaptive choice of experiments goes
back to Chernoff \cite{chernoff}. Discrete sequential monitoring also has
a long history of assigning boundaries to successive looks \cite{lan}.
Here each action remeasures part of a shared latent graph, and at each
deadline we constrain the probability of buying more information.
The companion analysis \cite{dynamics} studies how a choice of phase
perturbation changes the order of the number of readings. We restrict
the physical instrument and resolve differences in decision quality
at that order.

%% file: clock.tex
\section{Evidence in a stopped record}\label{sec:clock}
A record can be selected precisely because its apparent evidence is unusual.
The following argument locates the randomness in the part of the evidence
still to come.

\subsection{The full-graph input}
Let $R$ be the independent fair law on the $M$ signs, extended by the
observer's randomness. Define $F_a=\sum_{j\le n-2}\beta_{aj}Z_j$ for
$a\in\{P,Q\}$ and $\Gamma_{ab}=\sum_j\beta_{aj}\beta_{bj}$. We use the
following input from the shuffled likelihood lemma of \cite{dynamics}.
Under $R$, the full scores and full densities converge jointly to
\begin{equation}\label{eq:input}
 S\sim N(0,\Gamma),\qquad D_a=\exp(S_a-\Gamma_{aa}/2).
\end{equation}
The densities are bounded in second norm. We specify the input because a
central limit theorem for a few motifs would allow additional information in
other parts of the record. In \cite{dynamics} the density is approximated in
second norm by sums on vertex-disjoint copies. At fixed weighted degree, these
sums become products of the corresponding Hermite polynomials in independent
normal coordinates. Removing the cutoff gives \eqref{eq:input} by the Hermite
generating function and $\sum_j\beta_{aj}^2<\infty$. The score tails have
second moments bounded by the coefficient tails by orthogonality. We use
the exponential only after passing to the limit. All graph conclusions here
take this input as a hypothesis. In particular the full log likelihood ratio
$U_*=\log(D_P/D_Q)$ has law $N(\pm I/2,I)$, with plus under $P$.

\subsection{Predictable variance}
For this section allow a polynomial number of arbitrary single-link reports.
Given the past, the new report depends on the graph only through the selected
sign. Include independent controller coins, and use common rules under both
hypotheses. Pad stops with null reports and append reveals of every sign
for analysis. Under $R$ the conditional signs remain independent since each
report multiplies the density by a one-coordinate factor. Write $\E_t$
for conditional expectation after update $t$, $m=\E_t X$ and
$Y_t=\E_t(F_P,F_Q)^\top$. Only position $e_t$ changes in $m$, by $z_t$
with $\E_{t-1} z_t=0$, $|z_t|\le2$, $v_t=\E_{t-1}z_t^2\le1$. Multilinearity
gives
\[
 \Delta Y_t=z_t g_t,\qquad
 g_t=\E_{t-1}\partial_{e_t}(F_P,F_Q)^\top,\qquad
 K_t=\sum_{s\le t}v_s g_s g_s^\top .
\]
For $\ell=(1,-1)^\top$ call $T_t=\ell^\top K_t\ell$ the clock. It measures
the predictable variance of the evidence acquired so far.

\begin{theorem}[Completion of selected prefixes]\label{thm:clock}
Uniformly up to the last reveal,
\[
 \max_t\norm{g_t}=o_R(1),\qquad
 \Cov_t((F_P,F_Q)^\top)=\Gamma-K_t+o_R(1)
\]
in probability. At any fixed finite list of ordered stopping times, take
a joint subsequential limit of their predictions, clocks, stopped densities,
the full variables of \eqref{eq:input} and any tight, finite collection of
prefix statistics. Condition only on the included variables known by the
chosen stop, denoted by $\mathcal H$. In that limit
\[
 \mathcal L_R(S\mid\mathcal H)=N(Y,\Gamma-K),\qquad
 D_a^{\mathcal H}=\exp(Y_a-K_{aa}/2).
\]
With $U=Y_P-Y_Q-(K_{PP}-K_{QQ})/2$ and $D=I-T$,
\begin{equation}\label{eq:complete}
 \mathcal L_{P,Q}(U_*\mid\mathcal H)=N(U\pm D/2,D).
\end{equation}
In particular $U$ is the log likelihood of the included prefix in the
limiting experiment. Its own marginal law need not be normal.
\end{theorem}

\begin{proof}
We prove the variance assertion for a scalar score $F$ at fixed cutoff
and use polarization. Write $g_t=\E_{t-1}\partial_{e_t} F$ in this proof,
$K_t=\sum_{s\le t}v_s g_s^2$, $H=\nabla^2 F(X)$. Three estimates are needed.

\paragraph{A small Hessian.}
We have $\big\|\norm{H}_{\op}\big\|_4=O(n^{-1/4})$. By the triangle
inequality consider one normalized connected motif on $q$ vertices.
Bound the fourth moment by $\E_R\operatorname{tr}H^4$. Each of four copies
shares a differentiated edge with each neighboring slot of the trace.
Those edges are distinct within a slot. Every undifferentiated edge
must occur at least twice by centering. Thus every vertex occurs at least
twice. In equality each vertex has a unique partner slot, and each edge
forces both its vertices to have the same partner, by differentiation or
centering. Connectivity forces one partner for the whole copy, impossible
for the two prescribed neighbors. At most $2q-1$ free labels remain
against normalization $O(n^{-2q})$. There are finitely many identifications.

For fixed degree $d$ and positive integer $r$, a sign polynomial $B$ obeys
$\|B\|_{2r}\le(2r-1)^{d/2}\|B\|_2$. Expand $B=B_0+X_i B_1$ using
$\binom{2r}{2k}\le\binom rk(2r-1)^k$ by successive ratios, take the
$r$-norm triangle inequality and induct in the variables. As
$\|\partial_i F\|_2^2=O(1/M)$ by symmetry, the martingale maximal
inequality gives, for every fixed $p\ge2$,
\begin{equation}\label{eq:derbound}
 \Big\|\max_t|\E_t\partial_i F|\Big\|_p=O_p(M^{-1/2}),\qquad
 \Big\|\max_t\E_t(\partial_i F)^2\Big\|_p=O_p(M^{-1}).
\end{equation}
Here the subscripts on the deterministic bounds indicate dependence on
the moment order. A union bound gives the small maximum increment.

\paragraph{Repeated visits.}
Put $V_i=\sum_{t:e_t=i}v_t$ through the appended reveals and
$V_{\max}=\max_i V_i$. From any prefix the conditional expected future
sum at $i$ equals $1-m_i^2\le1$ by martingale isometry. Each crossing
of another two units has conditional probability at most $1/2$ and
overshoot at most one. Hence $\PP_R(V_i\ge3k)\le2^{-k}$ and
$\|V_{\max}\|_p=O_p(\log n)$. Also $K_{\rm end}$ has bounded moments
of every fixed order by summing $V_i\max_t|\E_t\partial_i F|^2$.
For a consecutive interval $J$ and predictable scalars $\xi_t$,
\[
 W_J(\xi)=\sum_{t\in J}v_t\xi_t\,\mathbf e_{e_t},\qquad
 \norm{W_J(\xi)}^2\le V_{\max}\sum_{t\in J}v_t\xi_t^2 .
\]
Here $\mathbf e_i$ denotes a coordinate vector.

\paragraph{Ordered covariance.}
Let $c_t=\Cov_{t-1}(F,\partial_{e_t}F)$. Isometry on all future increments
and $H_{ii}=0$ give
\[
 \E_R\sum_t v_t\xi_t c_t
 =\E_R\sum_{t<s}v_t\xi_t v_s g_s H_{e_te_s}.
\]
For fixed $t$ the old index stays fixed in later derivatives. All factors
other than $H$ are known before report $s$, so the full Hessian may replace
its conditional expectation under the outer expectation.
Pad to a power of two. Assign each ordered pair to the smallest dyadic
interval containing it. Its two child intervals $J,J'$ give a bilinear
form on $W_J(\xi),W_{J'}(g)$. Cauchy--Schwarz over the disjoint intervals
at a scale bounds their sum in absolute value by
\[
 \norm H_{\op} V_{\max}
      \left(\sum_t v_t\xi_t^2\right)^{1/2}K_{\rm end}^{1/2}.
\]
For $\E_R\sum v_t\xi_t^2\le1$, H\"older with exponents $4,8,2,8$ and
$O(\log n)$ scales bounds the expectation by $O(n^{-1/4}\log^2 n)$.
Take $\xi$ proportional to $c$ with deterministic normalization. This gives
$\E_R\sum v_t c_t^2=o(1)$.

For $i=e_t$ the exact variance change is
\begin{equation}\label{eq:update}
 \Delta\Var_t F
 =2z_t\{c_t-m_{i,t-1}\E_{t-1}(\partial_i F)^2\}-z_t^2g_t^2 .
\end{equation}
Indeed $F=B+X_i\partial_i F$ with $B,\partial_i F$ independent of $X_i$
given the prefix, so the second moment changes by $2z_t\E_{t-1}(B\partial_i F)$.
After adding $v_tg_t^2$ the remainder is a martingale difference. Its summed
second moments vanish by the covariance estimate, $\E_{t-1}z_t^4\le4v_t$
and \eqref{eq:derbound}. In particular summing $v_t$ times the squared
second maximum in \eqref{eq:derbound} costs $O(M^{-1})$ in expectation
by the moments of $V_i$. The maximal inequality proves the variance assertion.
At the end the conditional variance vanishes.

\paragraph{Removing the cutoff and identifying the law.}
The expected sum of squared discarded prediction increments is at most
the squared coefficient tail by isometry. Cauchy--Schwarz bounds the
uniform clock error in first norm. Conditional second moments of the
discarded score are a nonnegative martingale with small initial value,
which also controls the uniform error of conditional covariances in
probability. For the maximum derivative use
$3^{(2j-1)/2}\sqrt{2j/M}$ as the fourth-norm bound at a fixed position for
$Z_j$. It is summable against the factorially decreasing coefficients after
removing $M^{-1/2}$. Apply the maximal inequality before the union bound.

For any real projected direction $l$ write $x_t=l^\top g_t$ in vector
notation. The conditional expectation of
$\exp(i z_t x_t+v_t x_t^2/2)$ differs from one by at most
$K'v_t|x_t|^3$ when $|x_t|\le1$. Halt predictably before the projected
clock would exceed $l^\top\Gamma l+1$ or $|x_t|$ would exceed a slowly
vanishing threshold. The halt probability tends to zero. Telescope the
compensated factors from the selected stop to the last reveal against any
bounded continuous test of the included prefix. The product is bounded
on the halted path and the accumulated error tends to zero. Returning to
the original path with the exponential compensation clipped at the same
bound gives the asserted conditional characteristic function since
$K_{\rm end}\to\Gamma$. This proves the conditional normal law, including
singular covariances. Conditional expectations of the full densities give
the stopped ones by testing against the same prefix variables and using
uniform integrability. Gaussian integration gives $D_a^{\mathcal H}$.
Tilting the remaining normal by the appropriate full density proves
\eqref{eq:complete}.
\end{proof}

If $T\le V\le I$ almost surely for a deterministic $V$, append an independent
Gaussian increment of variance $V-T$ and mean $-(V-T)/2$ under $Q$.
The enlarged log likelihood has law $N(-V/2,V)$ under $Q$ by division of
the full characteristic function by the remaining Gaussian factor.
Exponential tilting gives $N(V/2,V)$ under $P$. The prefix can therefore
achieve at most $\Phi(\sqrt V/2)$. This uses a deterministic upper envelope
of the clock. Substituting a data-dependent time in the normal success
formula would be unjustified.

%% file: residual.tex
\section{The minimum remaining variance}\label{sec:residual}
Write $F=F_P-F_Q=\sum d_j Z_j$. The role of an edge in this score depends
on its neighbors. We first calculate how uneven these roles are and then
let an adversary spend precision unequally in response to the data.

\begin{lemma}[Sensitivities]\label{lem:gradient}
Under $R$, for every Lipschitz function $\psi$ on $[0,\infty)$,
\[
 \frac1M\sum_e\psi\big(M(\partial_e F(X))^2\big)
       \longrightarrow \E\psi(LG^2),\qquad
 \sum_{e\ne f}(\partial_e\partial_f F(X))^2\longrightarrow
 L_2:=\sum_j 2j(2j-1)d_j^2
\]
in first norm, where $G$ is standard normal. Both statements persist after
conditional expectation at an arbitrary stopped prefix.
\end{lemma}
\begin{proof}
At fixed cutoff consider $\sqrt M\,\partial_e Z_j$ for one fixed root
edge $e$. In the mixed moments both root vertices are fixed, and the
root edge is removed. Each free vertex has a remaining incidence. The
free vertices form a connected star or a single vertex. Each free label
outside the fixed roots must repeat. Equality in the leading label count
requires all free positions to avoid the fixed vertices and each free
label to occur twice. Its repeated incidences force the same partner
throughout the free component by connectivity. The partner has identical
incidences to the roots and cannot extend the component since its first
extra edge would fail to repeat. This also works for one free vertex,
whose root incidence determines its orientation. Thus only identical
pairings survive. The variances are $2j$ by symmetry, with a square counted
once per edge set. Different orders have independent normal limits. So do
the vectors at two vertex-disjoint roots, since every copy has a remaining
incidence to a root. The same counts bound all fixed even moments.

This argument applies jointly to several centered bounded variables at a
link, independent as vectors over links. In a pair of matched copies the
weight is the product of the respective covariances on the $2j-1$ remaining
edges. We will use this version for the pilot. Higher moments give uniform
integrability, and root pairs sharing a vertex form a vanishing fraction.
The two-root calculation gives a law of large numbers also for almost
everywhere continuous functions of polynomial growth under the limiting
normal law.

For the squared Hessian norm, orthogonality gives the mean. In its variance,
four copies have the same two differentiated edges in slots 1 and 2 and
another such pair in slots 3 and 4. Every label must repeat. Equality
forces identical disjoint pairs by connectivity, with partners prescribed
by differentiation. These terms cancel in the covariance. The remaining
patterns lose at least one free label. This works also for mixed orders.
The expected squared norms of the gradient and Hessian tails are bounded
by the tails of $L$ and $L_2$. Cauchy--Schwarz on differences of squares
and the Lipschitz bound remove the cutoff. Conditional contraction proves
the last assertion. In particular the derivatives here are evaluated at
the full signs, even though those signs need never be observed.
\end{proof}

\subsection{Paying for a posterior}
Let $H_e$ be the running half log likelihood of one sign against its
negative under the reference. Each paid report adds
$X_e\Delta_n+\sqrt{\Delta_n}G$ and $m_e=\tanh H_e$. Put
\[
 s_e=m_e\operatorname{atanh}m_e,\qquad
 w(s)=\operatorname{sech}^2 y\quad\text{where }\ y\tanh y=s,\ y\ge0.
\]
Then $w_e=1-m_e^2=w(s_e)$. At a purchase the conditional expected change
of $s_e$ is $\E_{t-1}[X_e\Delta H_e]=\Delta_n$ by conditioning on the
new posterior. The derivative of $y\tanh y$ is bounded by two in absolute
value. The conditional second moment of a change is thus at most
$4(\Delta_n+\Delta_n^2)$. The maximal inequality at any fixed finite
price cap gives, uniformly over all paid prefixes of length $N$,
\begin{equation}\label{eq:payment}
 \frac1M\sum_e s_e=N\Delta_n/M+o_R(1).
\end{equation}

\begin{prop}[Residual under arbitrary feedback]\label{prop:min}
For each $\epsilon>0$ there exists $b_0<\infty$ such that in any stopped
limit of Theorem~\ref{thm:clock} for paid Gaussian readings alone, before
appended reveals, with fixed finite cap and actual price $B$ included,
\begin{equation}\label{eq:residual}
 D=I-T\ \ge\ (1-\epsilon)A e^{-2\max(B,b_0)}
 \qquad\text{almost surely}.
\end{equation}
The threshold $b_0$ is independent of the cap and the sensing rule.
\end{prop}

\begin{proof}
For any prefix-measurable $0\le t_e\le w_e$ the product posterior gives
\begin{equation}\label{eq:clip}
 \Var(F\mid\mathcal F)\ge
 \E_R\!\left[\sum_e t_e(\partial_e F)^2-
   \tfrac12\sum_{e\ne f}t_et_f(\partial_e\partial_f F)^2
       \ \bigg|\ \mathcal F\right].
\end{equation}
Expand in products of $X_e-m_e$. The variance weight of each nonempty
support is its squared coefficient times $\prod_{e\in S}w_e$. On the right
the multiplier of this weight is
$\sum_{e\in S}u_e-\sum_{e<f\in S}u_e u_f$ for $u_e=t_e/w_e$,
discarding coordinates with zero variance. It is at most one by taking
expectations of $N-\binom N2\le1$ for the count of independent Bernoulli
events with probabilities $u_e$. Without the second term, this reasoning
would give the opposite bound at $t_e=w_e$.

As $s\to\infty$, $w(s)\sim4e^{-2s}$ since $y-s\to0$. Thus for small
$\tau>0$ there is $\rho_\tau\le1$ tending to one with
$\min(w(s),\tau)\ge\rho_\tau\min(4e^{-2s},\tau)$ for all $s\ge0$.
Use $t_e=\min(w_e,\tau)$. For fixed $\lambda>0$ define
\[
 \psi(a)=\inf_{s\ge0}\{a\min(4e^{-2s},\tau)+2\lambda s\}
 =\min\left\{a\tau,\
 \begin{cases}4a & 4a\le\lambda,\\
 \lambda(1+\log(4a/\lambda))&4a>\lambda.\end{cases}\right\}
\]
It is Lipschitz as an infimum of affine functions of slopes in $[0,\tau]$.
Apply this scalar inequality at the true $a_e=M(\partial_e F)^2$ and
$s_e$ before conditioning. By \eqref{eq:payment}, Lemma~\ref{lem:gradient}
and the conditional variance assertion of Theorem~\ref{thm:clock},
\[
 D\ge \rho_\tau\{\E\psi(LG^2)-2\lambda B\}-\tau^2 L_2/2
\]
in each joint limit. No oracle supplies the sensitivities to the controller.

On $B\le b$ choose $\tau=e^{-3b/2}$, $g=L\kappa$,
$\lambda=4g e^{-2b}$. For $a\ge e^{-b/4}$ and large $b$ the logarithmic
branch wins. At the left endpoint $a\tau/\lambda$ grows exponentially
and dominates $1+\log(4a/\lambda)$, and its derivative dominates thereafter.
On this range $\psi(a)/\lambda-2b=1+\log(a/g)$. Below it the centered
quantity lies between $-2b$ and zero. The omitted normal-square probability
is $O(e^{-b/8})$ and $\log(LG^2)$ is integrable. Hence
$\E\psi(LG^2)/\lambda-2b\to1$ by the definition of $\kappa$.
Since $\tau^2=o(\lambda)$ this proves the required bound on $B\le b$.
Take all rational $b\ge b_0$ simultaneously and decrease to $\max(B,b_0)$.
The limit was taken before restricting to the event of a low realized
price, so no conditional concentration estimate on a selected population
was assumed.
\end{proof}

%% file: allocation.tex
\section{Spending the precision}\label{sec:allocation}
The scalar price relation is attainable by a first exit. A pilot made
from these exits can also forecast which links deserve more effort. We
first check how well any strategy confined to separate links can do.

\subsection{Thresholds and the physical count}
Couple each link's increments to endpoints of $X_e t+B_e(t)$ spaced by
$\Delta_n$, with independent Brownian motions. For effort $s$ choose
$y\tanh y=s$. Stop on first reaching $\pm y$. At the exit the likelihood
ratio between the sign laws is $e^{\pm2y}$ by the Gaussian increment
ratio on bounded horizons and exhaustion by paths already exited.
The duration has a geometric tail at integer times because there is a
fixed positive chance to move more than $2y$ in one time unit under either
drift. The exit sign gives posterior mean $\pm\tanh y$ under $R$, with
squared mean $v_{\rm stop}(s)=1-w(s)$. The expected duration is $s$ by
stopping the compensated drift, first at bounded times and using the
bounded position up to exit. For zero effort make no purchase.

At a larger barrier the last signed exit determines the new posterior.
Conditional on the old signed exit, the expected additional duration is
the difference of the two efforts. Indeed the product of the true sign
and the new exit position has conditional expectation equal to the new
effort, by first conditioning on both signs of exit. The old product has
expectation equal to the old effort. The conditional variance of the
change in posterior mean equals the difference of the two squared
magnitudes by the martingale property.

For physical observations, purchase the endpoint of each needed interval
and simulate the intervening Brownian bridge with fresh coins. The bridge
law conditional on the endpoints is independent of the drift. A subsequent
barrier may be crossed within an already purchased interval. Keep the
simulated unused portion for continuation and charge the whole endpoint
when first bought. The cumulative rounding cost per link is at most
$\Delta_n$. Only signed exits enter future barrier choices and the
statistical calculations. This is an existence construction for a
randomized rule, with no charge for simulating conditional paths.

\subsection{Two benchmarks with no information from other links}
Define
\[
 v_{\rm fix}(s)=\E\tanh^2(s+\sqrt s\,G),\qquad
 J(v)=\sum_j d_j^2 v^{2j}.
\]
For either benchmark of Theorem~\ref{thm:price}, its optimal limiting success
at all sufficiently high hard prices $b$ is
$\Phi(\sqrt{J(v(b))}/2)$ using the respective curve $v$.

\paragraph{Separate records.}
Condition on a public random list. Suppose first the available records
are produced independently across links given the signs, each from its
own sign. Under $R$ the posterior means $m_e$ are centered independent
variables, $|m_e|\le1$, with $r_e=\E_R m_e^2=\E_R m_e X_e$. Give one whole
record as a single report per link. The predicted contrast is $F(m)$,
with variance
\begin{equation}\label{eq:sep}
 V_n=\sum_{j\le n-2}d_j^2
    \frac1{N_j}\sum_{S\simeq K_{2,j}}\prod_{e\in S}r_e .
\end{equation}
Take a subsequence where $V_n\to V$. Under $R$, $(F(X),F(m))$ tends to
a centered normal pair with variances $I,V$ and covariance $V$.
For fixed orders, in each mixed moment all edges repeat and so do
all labels. Equality in the leading label count forces identical pairs
by connectivity. Their weights are products of the relevant second
moments. Overlaps of different pairs lose a label and cost $O(1/n)$
for each fixed pattern, uniformly over the bounded weights. This is
the Gaussian pairing formula, taking a further subsequence for the
individual order variances if needed. Orthogonality removes the cutoff.
By Theorem~\ref{thm:clock}, the limiting difference of the two contrasts
is also a mixture of centered normals with variance $I-T$. Its marginal
is $N(0,I-V)$, so uniqueness of the Laplace transform forces $T=V$
almost surely. The deterministic completion identity then gives optimal
limiting success $\Phi(\sqrt V/2)$.

For a fixed list, $r_e=v_{\rm fix}(s_e)$ where $s_e$ is its effort.
For any bounded local stopping count at a link of expected reference
effort $s_e$,
\[
 s_e=\E_R[m_e\operatorname{atanh}m_e]\ge
        \sqrt{r_e}\operatorname{atanh}\sqrt{r_e}
\]
by convexity from the positive power series in $m_e^2$. Thus
$r_e\le v_{\rm stop}(s_e)$. H\"older on a uniform injective motif embedding
bounds the inner average of \eqref{eq:sep} by $M^{-1}\sum_e r_e^{2j}$
since each individual edge is uniform. Consequently
$V_n\le M^{-1}\sum_e J(v(s_e))$.

\paragraph{A cap even when the entire test may stop.}
For a fixed list give all answers up to the cap. For separate stopping
rules fix their deterministic opportunity list and temporarily ignore
global termination. Truncate each potential local count at
$\lfloor K/\Delta_n\rfloor$, with $K$ a large fixed constant. At any
truncation grant the true sign to the comparison experiment, so it can
simulate subsequent data. Use the first deterministic prefix at which the
sum of expected truncated efforts reaches $M(b+\epsilon)$, or the end if
there is no such crossing. The sum is at most $M(b+\epsilon)+\Delta_n$.
At a crossing the actual truncated sum has variance at most $MK^2$ under
$R$ by independence. Thus the original test must have stopped within the
prefix with probability tending to one, since the actual untruncated
spending without global termination dominates this sum. The same holds
under both alternatives by the bounded second moments in \eqref{eq:input}.
Replaying this prefix with the grants therefore suffices up to vanishing
error. The enhanced local records are independent under $R$. The grants
can increase their $r_e$ by at most the respective truncation probabilities.
The average increase is at most $(b+\epsilon+o(1))/(K-\Delta_n)$ by the
effort bound. Its effect on the H\"older bound is at most $L$ times that
increase since $J'\le L$. This comparison allows arbitrarily long finite
opportunity lists. The estimates are uniform by subsequence selection
and hence also apply when a public random list is chosen.

\paragraph{Uniform effort at large price.}
For either $v$, the tangent to $J(v(s))$ at a sufficiently large $b$
majorizes this function on the whole half-line. To verify this, write
$w_v=1-v$. For local exits, differentiation of $s=y\tanh y$ gives
$w_v\sim4e^{-2s}$, $w_v'/w_v\to-2$, $w_v''/w_v\to4$. For a fixed list,
symmetrizing the density of $s+\sqrt{s}G$ gives
\[
 w_v(s)=\frac{e^{-s/2}}{\sqrt{2\pi s}}\int_{\R}
                 e^{-u^2/(2s)}\operatorname{sech}u\dd u .
\]
The integral tends to $\pi$ by $t=e^u$, with first and second derivatives
$O(s^{-2})$ and $O(s^{-3})$ by integrability of all polynomial moments
of the hyperbolic secant. Thus $w_v\sim\sqrt{\pi/(2s)}e^{-s/2}$, with
derivative ratios tending to $-1/2,1/4$. Since $J$ has bounded second
derivative and $J'(1)=L>0$, both composites are eventually strictly
concave with $s(J\circ v)'(s)\to0$. Their tangents approach $I$ uniformly
on each fixed initial interval, where the functions are strictly below $I$.

Apply the tangent at $b$ to the average effort bound. Let $K\to\infty$
and then $\epsilon\downarrow0$. Uniform fixed counts attain the first
bound. For the second, give every link the same exit effort just below
$b$, using finitely many opportunities per link up to the whole cap.
Independence and the duration bound give concentration at the prescribed
price under $R$, hence under either alternative. Abort at the cap if
necessary. Let the slack vanish. Finally $I-J(v(b))\sim L w_v(b)$ and
the derivative of $\Phi(\sqrt I/2)$ in $I$ is $h/4$. This proves the two
benchmark gaps in Theorem~\ref{thm:price}.

\subsection{One revision using the other links}
\input{pilot}
\newpage
\begin{prop}[A schedule with saved evidence]\label{prop:save}
For each $a>A$ a single pilot and one adjustment of the relative
precisions suffice for every finite increasing grid of prices $s\ge s_0(a)$.
The cumulative price at each potential checkpoint tends in probability
to $s$. The observer can save statistics there with joint limits
\[
 U_s=B(V_s)\pm V_s/2,\qquad V_s=I-a e^{-2s},\qquad
 U_*=B(I)\pm I/2 ,
\]
where $B$ is one standard Brownian motion. Potential checkpoints describe
the schedule if allowed to continue regardless of earlier global decisions.
Any fixed positive extra slack permits a deterministic final cap with
vanishing probability of abort.
\end{prop}

\begin{proof}
Use pilot effort $p_{\rm pil}>0$ on every link, retaining the exit means
$m_e=\pm\sqrt r$ with $r=v_{\rm stop}(p_{\rm pil})$. At a fixed cutoff
$J_0$ containing a nonzero contrast define
\[
 F^{(0)}=\sum_{j\le J_0}d_j Z_j,\quad
 H_0=\sum_{j\le J_0}2j d_j^2 r^{2j-1},\qquad
 L_e=\sqrt M\,\partial_e F^{(0)}(m)/\sqrt{H_0}.
\]
The derivative uses only the other pilot signs. At each $s$ continue
link $e$ to total effort $s+u(L_e)$, for a bounded continuous $u$ with
$\E u(G)=0$. Choose $s_0>p_{\rm pil}+\|u\|_\infty$. This one vector
of offsets serves the whole schedule. See Figure~\ref{fig:offset}.

\input{offset}

Under $R$, conditional on the pilot signs, continuing paths are independent
over links. The conditional expected additional durations are
$s+u(L_e)-p_{\rm pil}$ with uniformly bounded variances at each fixed
checkpoint. The pilot durations themselves obey a law of large numbers.
The paired version of Lemma~\ref{lem:gradient} applies to $(X_e,m_e)$
with variances $1,r$ and covariance $r$. It gives the empirical limit
\begin{equation}\label{eq:root}
 \left(L_e,\sqrt M\,\partial_e F(X)\right)
 \ \Longrightarrow\ \left(G,\sqrt{H_0}G+\sqrt{L-H_0}G'\right)
\end{equation}
for independent standard normals $G,G'$. Use a finite full cutoff first.
The covariance is $\sqrt{H_0}$ since the $2j-1$ matched edge factors
have covariance $r$ each. The gradient tail bound then removes the full
cutoff for the weighted second moments below. In particular the average
offset tends to zero. The duration estimates, bridge accounting and a
finite union give convergence of all potential prices under $R$, hence
under both alternatives.

Process only ideal signed exits in a fixed link order at each stage.
Their reference posterior is a product at every prefix, even though
the thresholds use all pilot signs. At completion of a checkpoint,
$w_e=w(s+u(L_e))$. By the centered expansion of \eqref{eq:clip},
\[
 \Var(F\mid\mathcal F_s)\le
 \E_R\!\left[\sum_e w_e(\partial_e F(X))^2\mid\mathcal F_s\right].
\]
The right side counts each nonempty support with its cardinality as
multiplier. By \eqref{eq:root} the inner sum converges in first norm to
\[
 D^+(s)=\E[(L-H_0+H_0G^2)w(s+u(G))].
\]
The conditional expectation preserves this limit. In particular the
correlation between forecast and squared derivative has been retained.

As $s$ grows the leading coefficient of $D^+(s)$ in units of $e^{-2s}$
is $4\E[(L-H_0+H_0G^2)e^{-2u(G)}]$. First take $u$ to be $\log|G|$
clipped at $\pm K$ and centered, interpreted as a function of its
argument with the clipped value at zero. As $K\to\infty$,
$\E G^2e^{-2u(G)}\to\kappa$ by log integrability and domination before
centering by $1+G^2$. Then choose large finite $p_{\rm pil},J_0$ to
make $H_0$ close to $L$ with the clipping held fixed. These choices
make the coefficient strictly less than $a$. Increase $s_0$ until
$D^+(s)<ae^{-2s}<I$ for every $s\ge s_0$.

The predictions and covariance clock of Theorem~\ref{thm:clock} are
observable in the signed records. For a continuation, $v_t$ is the
difference of the two squared exit magnitudes. Use all motif products
at the current posterior, including products of multiple updates.
At each potential checkpoint the clock has crossed $V_s$ with probability
tending to one by the strict residual bound, and its largest jump vanishes.
Save $Y_P-Y_Q-(K_{PP}-K_{QQ})/2$ at the first crossing, using the checkpoint
itself on a miss. Keep collecting exits as scheduled. These ordered
internal stops change no purchases and have deterministic limiting
clocks. Include all earlier saved statistics in \eqref{eq:complete}.
Divide the conditional full-margin characteristic functions at successive
stops by the nonzero Gaussian factor for the remaining variance, using
iterated conditioning. This gives independent normal increments of
variance $V_{s'}-V_s$ and drift $\pm(V_{s'}-V_s)/2$, starting at zero.
The last increment is already given by \eqref{eq:complete}.
\end{proof}

For a hard cap use $s=b-\alpha$ with fixed positive $\alpha$ and the
sign of the saved statistic. Let $a\downarrow A$ and $\alpha\downarrow0$
after taking the large-price comparison. Proposition~\ref{prop:min} and
the deterministic upper envelope at the end of Section~\ref{sec:clock}
give the matching converse with coefficient $hA/4$. This finishes
Theorem~\ref{thm:price}.

%% file: pilot.tex
For the pair in Section 1 the first nonzero contrast multiplies $Z_3$.
Imagine that each pilot produces a signed estimate $m_e$ of the corresponding
link, all of the same magnitude. The coefficient of $m_{uv}$ in the
unnormalized $K_{2,3}$ sum is
\[
 \sqrt{N_3}\,\partial_{uv} Z_3(m)
 =\sum_{(a,b)\in\{(u,v),(v,u)\}}\ %
   \sum_{w\notin\{u,v\}} m_{wb}
   \sum_{\{i,j\}\subseteq [n]\setminus\{u,v,w\}} m_{ai}m_{wi}m_{aj}m_{wj}.
\]
Here $a,w$ are the two centers. The inner sum is
$((\sum_i z_i)^2-\sum_i z_i^2)/2$ for $z_i=m_{ai}m_{wi}$ over the indicated
vertices. The sign at $uv$ never appears. A small example shows why this
matters before any normal approximation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.89cm,y=.92cm,font=\small,
  vertex/.style={circle,fill=white,inner sep=1pt,minimum size=12pt,draw=ink,text=ink}]
\foreach \k/\a/\b/\w/\i/\j/\s in {0/0/1/2/3/4/+,1/0/1/3/2/4/-,2/0/1/4/2/3/-,
                                 3/1/0/2/3/4/-,4/1/0/3/2/4/+,5/1/0/4/2/3/+}{
 \begin{scope}[shift={({2.78*\k},0)}]
 \coordinate (A) at (0,1.90);
 \coordinate (W) at (0,.48);
 \coordinate (B) at (1.72,2.38);
 \coordinate (I) at (1.72,1.19);
 \coordinate (J) at (1.72,0);
 \draw[sea,thick] (A)--(I) (A)--(J) (W)--(B) (W)--(I) (W)--(J);
 \draw[ink,densely dotted,line width=1pt] (A)--(B);
 \ifnum\k=1 \draw[rust,line width=1.9pt] (A)--(I);\fi
 \ifnum\k=2 \draw[rust,line width=1.9pt] (A)--(I);\fi
 \ifnum\k=3 \draw[rust,line width=1.9pt] (W)--(B);\fi
 \node[vertex] at (A) {\a};
 \node[vertex] at (W) {\w};
 \node[vertex] at (B) {\b};
 \node[vertex] at (I) {\i};
 \node[vertex] at (J) {\j};
 \node[ink] at (.86,-.5) {\large $\s 1$};
 \end{scope}}
\end{tikzpicture}
\caption{The six copies containing link $01$ on five vertices. Remove its
dotted factor in every product. With positive pilot signs all six remaining
products agree. Change just $02$ to negative. The three copies containing
that link, drawn in orange, change sign. The labels below give the products
after dividing by the common fifth power of the pilot magnitude.}
\label{fig:pilot}
\end{figure}

Among the $2^{10}$ possible pilot sign patterns, the rescaled coefficient
in Figure~\ref{fig:pilot} vanishes on $512$. It is $+2$ or $-2$ on $192$
patterns each and $+6$ or $-6$ on $64$ each. This counts patterns equally.
Zero sensitivity here concerns the displayed score alone. The best decision
on the graph can still use other terms of the likelihood.

%% file: offset.tex
\begin{figure}[hb]
\centering
\begin{tikzpicture}[x=3.37cm,y=1.25cm,font=\small]
 \foreach \y in {-1,0,1}{
   \draw[pale] (0,\y)--(3,\y);
   \node[left,ink] at (0,\y) {$\y$};}
 \foreach \x in {0,1,2,3}{
   \draw[pale] (\x,-1.67)--(\x,1.85);
   \node[below,ink] at (\x,-1.67) {$\x$};}
 \draw[ink] (0,1.85)--(0,-1.67)--(3,-1.67);
 \draw[ink,densely dashed] (0,0)--(3,0);
 \draw[sea,line width=1.5pt] plot coordinates {\curvewide};
 \draw[rust,line width=1.35pt,dashed] plot coordinates {\curvenarrow};
 \node[right,sea] at (3,1.62) {$K=2$};
 \node[right,rust] at (3,1.02) {$K=0.75$};
 \node[ink,rotate=90] at (-.40,.1) {change in effort};
 \node[ink] at (1.5,-2.40) {absolute pilot forecast $|L_e|$};
\end{tikzpicture}
\caption{The same offset applies at every subsequent checkpoint. The forecast
uses all relevant pilot signs except that of the link receiving the offset.
Clipping $\log |L_e|$ at $\pm K$ before centering limits the transfer of
effort. The offsets have zero mean under the limiting forecast distribution.}
\label{fig:offset}
\end{figure}

%% file: mean.tex
\section{Why most decisions can stop early}\label{sec:mean}
The full-graph decision itself makes errors. To approach its success, it
is expensive to disagree on a clear case and cheap to disagree close to
a tie. The converse below accounts for both the magnitude of that loss
and the rarity of a sign reversal.

\begin{proof}[Lower bounds for Theorem~\ref{thm:time}]
The hard maximum follows by inverting Theorem~\ref{thm:price}.
For the mean, price only under $Q$. Pass to a subsequence attaining the
finite lower limiting mean $b$ at fixed $x$. Truncate at price
$(1+b)e^{2x}$ for this graph limit. At truncation on a path requesting
more, decide $P$. The additional loss is bounded by the $Q$ probability
of that branch, hence by $e^{-2x}$ in the limit by Markov's inequality.
This works even when the mean under $P$ is unrestricted. Take a further
joint limit including the truncated price $B$ and the decision.
Then $\E_Q B\le b$.

For $Z=U+T/2$, equation \eqref{eq:complete} and the full normal law give
$\E_Q\exp(tZ-t^2T/2)=1$ for every real $t$. Since $T\le I$, $Z$ has
uniformly sub-Gaussian tails. The best truncated decision has gap
\begin{equation}\label{eq:excess}
 \tfrac12\E_Q R_0(U,D),\qquad
 R_0(u,d)=\E[(e^{u-d/2+\sqrt d\,G}-1)_+]-(e^u-1)_+ .
\end{equation}
Indeed subtract the two positive likelihood contrasts under $R$ and
use uniform integrability. This is half the mean of $|1-e^{U_*}|$
on outcomes where the full sign disagrees with the prefix decision,
with a fixed tie convention. In particular it is at most
$e^{-x}+e^{-2x}$.

Write $w=\max(|U|,x^{-2})$ and $\rho=x^{-1/4}$. Except on a set of $Q$
probability $o(1/\log x)$,
\begin{equation}\label{eq:necessary}
 |U|\le x^{1/8},\qquad D< w^2/[2(1-\rho)x].
\end{equation}
The first bound follows from the uniform tails. If the second fails
in that range then $D\ge x^{-5}/2$. For $u=U,d=D$ integrate the normal
in \eqref{eq:complete} on the other side of zero at distances from $d/x$
to $2d/x$. The payoff there is at least $c_1 d/x$ and the density is
at least $(2\pi d)^{-1/2}\exp[-u^2/(2d)-c_2(|u|+1)]$ since $d\le I$.
Thus the conditional excess is at least
\[
 c_3 d^{3/2}x^{-2}\exp[-(1-\rho)x-c_2(x^{1/8}+1)].
\]
The mean constraint in \eqref{eq:excess} and $\rho x=x^{3/4}$ bound the
exceptional probability by less than any inverse power eventually.

On \eqref{eq:necessary}, $D=O(x^{-3/4})$, so Proposition~\ref{prop:min}
forces $B>b_0$ for large $x$ and
\[
 B\ge\tfrac12\log\big(2A(1-\epsilon)(1-\rho)x\big)-\log w .
\]
Also $U-U_*\to0$ in $Q$ probability by \eqref{eq:complete}. For a lower
bound on the mean replace $\log w$ upwards by $\log\max(|U|,\zeta)$
for fixed small $\zeta>0$ and large $x$. This has bounded negative part
and uniformly integrable positive tail. Its expectation on the good event
tends to $\E_Q\log\max(|U_*|,\zeta)$. The lost probability times $\log x$
vanishes. Send $x$ to infinity and then $\zeta,\epsilon$ to zero.
Interchange the two laws to obtain the other bound.
\end{proof}

The condition suggests continuing when the current absolute margin is small
compared with $\sqrt{2xD}$. We will use a varying threshold to make one rule
attain both bounds and control its whole price distribution. The construction
is in Section~\ref{sec:achieve}. First we need the exact decision at finitely
many chances to stop.

%% file: deadlines.tex
\section{Optimal decisions at several deadlines}\label{sec:bands}
At each price $b_1<\dots<b_k$ the observer must decide whether to pay
for a further reading. Impose upper bounds $1\ge p_1\ge\dots\ge p_k=0$
on the fractions that go further, with a deterministic last cap. Each
$p_i$ is a fraction of the \emph{original} population. We require the
bounds either under the prior mixture or separately under both laws.

Consider Gaussian margins $U_i=B(V_i)\pm V_i/2$ at
$0<V_1<\cdots<V_k\le I$. Here $B$ is standard Brownian motion with the
plus sign under $P$. Start with all cases. Among cases still active, keep
$|U_i|<z_i$ with width chosen so the surviving fraction is $p_i$. Decide
by the current sign on all other paths, and on every path left at the last
stage. Reflection gives the same survival probabilities under both laws.
The positive continuous densities after any nonempty continuation determine
the cutoffs, allowing zero and infinity. Denote this success by $S(V,p)$.

\begin{theorem}[Finite deadlines]\label{thm:bands}
For $0<\epsilon<1$ and all sufficiently large first prices $b_1$, put
$V_i^\pm=I-(1\mp\epsilon)A e^{-2b_i}$. The optimal limiting success satisfies
\[
 S(V^-,p)\ \le\ S_{\rm opt}\ \le\ S(V^+,p).
\]
The upper bound holds for every limiting upper success under the limiting
upper probability constraints. The lower bound is attainable in limiting
lower success. The threshold on $b_1$ depends on the pair and $\epsilon$.
The list is finite and fixed in each graph limit.
\end{theorem}

\begin{proof}
Use $Q$ likelihood units and suppress the factor $1/2$. With
$g(u)=\max(1,e^u)$ and
$\mathcal P_v f(u)=\E f(u-v/2+\sqrt v\,G)$, assign nonnegative prices
$\lambda_i$ to continuation under the mixture. The Gaussian recursion is
\begin{equation}\label{eq:bellman}
 f_k=g,\qquad
 f_i(u)=\max\{g(u),\mathcal P_{V_{i+1}-V_i}f_{i+1}(u)
                          -\lambda_i(1+e^u)\}.
\end{equation}
Compute the band widths forward, then choose prices backward. The gain before
paying the current price, expressed per unit of mixture mass, is
\[
 [\mathcal P_{V_{i+1}-V_i}f_{i+1}(u)-g(u)]/(1+e^u).
\]
It is symmetric and nonincreasing in $|u|$. In the posterior probability
$\pi=e^u/(1+e^u)$ the continuation value is a supremum of affine functions,
one for each fixed rule on the future increments. It is symmetric in the
hypotheses and lies between current success and one since the observer may
stop at the next occasion. Subtracting current success on $[1/2,1]$ gives
a nonnegative convex function vanishing at one. Take its value at $z_i$
as the price, using zero at infinity and following the bands on ties.
The resulting penalized optimum is $\mathcal P_{V_1}f_1(0)/2$. Adding back
$\sum_{i<k}\lambda_i p_i$ proves constrained optimality under the mixture.
The same rule satisfies the separate constraints.

For arbitrary sensing, include in the prefix at each deadline the activity
and continuation indicators, any decision already made and all earlier
selected variables. After stopping append null observations. In a joint
subsequential limit let $\mathcal H_i$ be the resulting nested information,
$u_i$ the prefix log likelihood and $T_i$ its clock. Proposition~\ref{prop:min}
gives $T_i\le V_i^+$ almost surely. For $i<j$ and deterministic $V\ge V_j^+$,
\begin{equation}\label{eq:interpolate}
 \E_Q[\mathcal P_{V-T_j}f(u_j)\mid\mathcal H_i]
              =\mathcal P_{V-T_i}f(u_i)
\end{equation}
for nonnegative measurable $f$, including the trivial start $T_0=u_0=0$.
For $V=I$ use conditional completion \eqref{eq:complete} and iterated
conditioning. For smaller $V$ divide the conditional characteristic functions
by the nonzero deterministic Gaussian multiplier of the last $I-V$. For
larger $V$ add the independent increment. This identity preserves the
dependence of the accumulated evidence on its observation time.

Use \eqref{eq:bellman} with $V_i=V_i^+$. Conditional on any reached prefix,
the penalized value in $Q$ units is at most $\mathcal P_{V_i-T_i}f_i(u_i)$.
For a stop this follows from convexity of the payoff in the likelihood and
$f_i\ge g$. For continuation, backward induction using
\eqref{eq:interpolate} gives at most
\[
 \mathcal P_{V_{i+1}-T_i}f_{i+1}(u_i)-\lambda_i(1+e^{u_i})
 \ \le\ \mathcal P_{V_i-T_i}f_i(u_i)
\]
because the operators preserve $1+e^u$. The paid indicator is known at
the prefix. Apply \eqref{eq:interpolate} at the start and restore the
penalties. Bounded second moments of the likelihoods justify passing
rewards and costs to the limit.

For attainment choose $A<a<(1+\epsilon)A$ in Proposition~\ref{prop:save}.
Use the saved statistics at prices
$s_i=b_i-\tfrac12\log((1+\epsilon)A/a)$, which give the times $V_i^-$.
The positive slack lets the observer abort on reaching an actual ceiling
before completing its checkpoint. The probability of any such abort tends
to zero. Continue directly to the next checkpoint without padding the
reading count. Crossing $b_i$ requires having continued past checkpoint $i$,
apart from the negligible exceptions. Joint convergence and continuity of
the band events give the desired limits.
\end{proof}

\paragraph{Conditional widths in practice.}
At $V=(0.32,0.70,1.50,2.40)$ and $p=(0.55,0.18,0.06,0)$ the first three
half-widths are $0.44463,0.29703,0.43462$. The widths need not decrease.
At the second stage, using the unconditional $18\%$ band leaves only about
$12.78\%$ of the original population. Numerical forward integration gives
success $0.68712122$, also obtained by adding back the prices in
\eqref{eq:bellman}.

\section{How much does one exception buy?}\label{sec:transition}
Let $z(V,p)$ be the absolute $p$ quantile of $N(-V/2,V)$ and put
$z_0(p)=z(I,p)$. For one deadline with unrestricted continuation, give the
full graph to the exceptional fraction for the converse. For attainment,
add a second finite deadline as large as needed, and then let it increase.
Its unconditional excess bounds the excess on the selected fraction by
nonnegativity given the graph and the observer's noise. Thus we may use
Theorem~\ref{thm:bands} with Gaussian last time $I$ in the sense of an
infimum of gaps. No physical observer receives a free exact graph.

\subsection{A positive expression for the loss}
At partial time $V=I-d$, the two-price comparison with full continuation
has gap $B_I(d,p)$. Under $Q$ write the partial margin density as $q_V$.
For positive $u$ the conditional excess in likelihood units is
\[
 \E_Q[(1-e^{U_*})_+\mid U=u]
 =\Phi(-u/\sqrt d+\sqrt d/2)-e^u\Phi(-u/\sqrt d-\sqrt d/2).
\]
Integrate this against $q_V(u)$ from $z=z(V,p)$ to infinity. The negative
side contributes equally and cancels the prior factor. To avoid cancellation
in the displayed difference, write the full negative margin as $-w$ and
use $(1-e^{-w})e^{(w+u)/2}=2\sinh(w/2)e^{u/2}$. The last exponential
cancels the tilt in $q_V$. Substitute $u=z+\sqrt d\,t$, $w=\sqrt d\,y$,
$a=z/\sqrt d$. This gives exactly
\begin{equation}\label{eq:bandloss}
 B_I(d,p)=dh\sqrt{I/V}\int_{t,y\ge0}
 e^{-(z+\sqrt d\,t)^2/(2V)}
 \frac{2\sinh(\sqrt d\,y/2)}{\sqrt d}\,\varphi(a+t+y)\dd t\dd y.
\end{equation}
Dropping the first exponential and replacing the hyperbolic factor by $y$
gives, by integration at fixed $t+y$,
\begin{equation}\label{eq:H}
 H(a)=\tfrac12\int_0^\infty u^2\varphi(a+u)\dd u
 =\tfrac12\big[(1+a^2)\Phi(-a)-a\varphi(a)\big].
\end{equation}
It decreases strictly from $1/4$ to zero, with
$H(a)\sim\varphi(a)/a^3$ at infinity.

\begin{prop}[Individual prices]\label{prop:single}
Fix $0<p_0<1$. Define $d_p$ and $b(p)$ by
\begin{equation}\label{eq:hp}
 h d_p H(z_0(p)/\sqrt{d_p})=\delta,\qquad
 b(p)=\tfrac12\log(A/d_p).
\end{equation}
For a target gap $\delta=e^{-x}$ and an overrun allowance $0\le p\le p_0$,
the individual minimum price is $b(p)+o(1)$ uniformly in $p$.
\end{prop}

\begin{proof}
The left side of \eqref{eq:hp} increases continuously from zero to infinity
with $d_p$, and $d_p\to0$ uniformly by boundedness of $z_0(p)$. We have
$z(I-d,p)=z_0(p)(1+O(d))$ uniformly, including zero. The derivative of
the band mass in its width is bounded below on this compact range, and
its variance derivative is $O(z)$ by integration.

When $a$ stays bounded, apply dominated convergence in \eqref{eq:bandloss}.
The bound $2\sinh(\sqrt d\,y/2)/\sqrt d\le y e^{y/2}$ for $d\le1$
gives $B_I(d,p)/(dh H(a))\to1$.
For $a\to\infty$ set $t=T/a$, $y=Y/a$ and remove the factor
$\varphi(a)/a^3$. The integrand is dominated by $Y e^{-T-Y/2}$ for large
$a$. Its integral is $e^{-z^2/(2V)}+o(1)$ by boundedness of $z$. In particular
$\log(B_I(d,p)/(dh))=-a^2/2-3\log a+O(1)$ in this regime.

Fix $r'>0$ different from one and put $d=r'd_p$. For bounded
$a_0=z_0(p)/\sqrt{d_p}$ the gap ratio to $\delta$ is
$r'H(a_0/\sqrt{r'})/H(a_0)+o(1)$, separated from one in the direction
of $r'-1$. For diverging $a_0$ its logarithm is
$(1-1/r')a_0^2/2+O(1)$ since $d_p a_0^2$ is bounded. These comparisons
bracket the target uniformly by subsequences. Apply Theorem~\ref{thm:bands}
at the proposed price plus and minus any fixed positive offset with
$\epsilon$ small enough to preserve the separation. Feasibility is monotone
in price.
\end{proof}

At $p=0$ this gives $d_p=D_H=4\delta/h$, hence $b(0)=b_H$. For fixed
$0<p<1$ it gives $b(p)=\tfrac12\log(2Ax)-\log z_0(p)+o(1)$.
At $p=e^{-\xi x}$ with $0<\xi<1/2$, use $z_0(p)\sim p/(2h)$ and
$a_0^2\sim 2(1-2\xi)x$ to obtain
\[
 b(p)=\xi x+\tfrac12\log x+\log(2h\sqrt{2A(1-2\xi)})+o(1).
\]

\subsection{The transition and the cost of a hard maximum}
Suppose $r_x(p)=p/(4\sqrt{h\delta})\to r<\infty$. For fixed
$t_1\ge t_2>0$ and prices with $A e^{-2b_i}=D_Ht_i$, the optimal gap
divided by $\delta$ converges to
\begin{equation}\label{eq:twoloss}
 t_2+F_r(t_1-t_2),\qquad
 F_r(t)=4t H(r/\sqrt t)\quad(t>0),\qquad F_r(0)=0 .
\end{equation}
Indeed the Gaussian gap for times $V_1<V_2$ equals
$\Phi(\sqrt I/2)-\Phi(\sqrt{V_2}/2)+B_{V_2}(V_2-V_1,p)$.
The first term charges the final residual, the second just the increment
lost on early decisions. Apply the bounded-$a$ comparison with $V_2\to I$,
$z_0(p)\sim p/(2h)$ for positive $p$, then let the variance slack vanish.
The same formula at equal times is the hard-price result.

Give the maximum extra price $\eta>0$ and put $\lambda=e^{-2\eta}$. The
saving from $b_H$ at the first deadline converges to
\begin{equation}\label{eq:saving}
 \tfrac12\log T_\lambda(r),\qquad
 T_\lambda(r)=\lambda+F_r^{-1}(1-\lambda).
\end{equation}
Unrestricted continuation corresponds to $\lambda=0$ by
Proposition~\ref{prop:single}. For $r>0$, $F'_r(t)=2\Phi(-r/\sqrt t)$
lies strictly between zero and one. Thus $1<T_\lambda(r)<T_0(r)$ for
$0<\lambda<1$, with $T_\lambda(r)\to1$ as $\lambda\uparrow1$.
A maximum optimal up to $o(1)$ precludes any fixed positive saving on
every bounded $r_x(p)$, by relaxing to each fixed positive $\eta$ and
taking subsequences. The individual saving at $r=1$ is over half a price
unit. This incompatibility motivates the next question.

\input{tradeoff}

%% file: tradeoff.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.8cm,y=5.5cm,font=\small]
 \foreach \y in {0,0.2,0.4,0.6,0.8}{
   \draw[pale] (0,\y)--(2,\y);
   \node[left,ink] at (0,\y) {$\y$};}
 \foreach \x in {0,0.5,1,1.5,2}{
   \draw[pale] (\x,0)--(\x,.85);
   \node[below,ink] at (\x,0) {$\x$};}
 \draw[ink] (0,.85)--(0,0)--(2,0);
 \draw[ink,line width=1.4pt] plot coordinates {\curvefree};
 \draw[sea,line width=1.35pt,dashed] plot coordinates {\curvelarge};
 \draw[rust,line width=1.35pt] plot coordinates {\curvemedium};
 \draw[ink,line width=1.5pt,dotted] plot coordinates {\curvesmall};
 \node[right,ink] at (2,.837) {no cap};
 \node[right,sea] at (2,.739) {$\eta=0.5$};
 \node[right,rust] at (2,.582) {$\eta=0.1$};
 \node[right,ink] at (2,.379) {$\eta=0.01$};
 \node[ink,rotate=90] at (-.255,.425) {saving at the first deadline};
 \node[ink] at (1,-.16) {scaled overrun allowance $r$};
 \fill[ink] (1,.5232835) circle (2pt);
 \fill[rust] (1,.3240545) circle (2pt);
\end{tikzpicture}
\caption{What a more generous maximum buys. At $r=1$, allowing an extra
$0.1$ at the maximum saves $0.32405$ at the first deadline. With unrestricted
continuation the saving is $0.52328$. The horizontal axis at zero saving
is the case of an optimal maximum with no slack. Curves use \eqref{eq:saving}.}
\label{fig:saving}
\end{figure}

%% file: universal.tex
\section{One policy for every deadline}\label{sec:all}
The two-deadline conflict occurs on a shrinking set of hard decisions. To price
it, we can discard the graph parameters after rescaling this set. We must retain
the effect of selection at all earlier deadlines.

\subsection{A comparison with unit initial density}
Write $u$ for the saving from $b_H$ at the \emph{individual} optimum. For $u\ge0$
define $a(u)$ and $r(u)$ by
\[
 4e^{2u} H(a(u))=1,\qquad r(u)=e^u a(u).
\]
Both increase continuously from zero to infinity. An allowance
$p=4r(u)\sqrt{h\delta}$ has individual price $b_H-u+o(1)$, uniformly on
each compact interval of savings, by Section~\ref{sec:transition}.

Take any finite grid $u_1>\dots>u_m=0$ and any common extra price $\eta\ge0$.
Put $t_i=e^{2(u_i-\eta)}$. For $y\ge0$ let
\[
 R(y,t)=\sqrt{t}\,\varphi(y/\sqrt{t})-y\Phi(-y/\sqrt{t}).
\]
This is the expected increase in the positive part upon adding $N(0,t)$
to either $y$ or $-y$. Start with unit density $f_1(y)=1$ on the line.
It has infinite total mass. Choose the retained half-widths $z_i$ successively by
\begin{equation}\label{eq:unitbands}
 \int_0^{z_i} f_i(y)\dd y=r(u_i),\qquad
 f_{i+1}=(f_i\one_{[-z_i,z_i]})*\varphi_{t_i-t_{i+1}}\quad (i<m).
\end{equation}
Here $\varphi_v$ is the centered density with variance $v$, and $z_m=0$.
These even densities stay between zero and one. The next half-mass is strictly
smaller than the last and convolution gives strict positivity, so each cutoff
is well defined. Define
\begin{align}
 {\cal L}(\eta;\mathbf u)
  &=4\sum_{i=1}^m\int_{z_i}^\infty f_i(y) R(y,t_i)\dd y \label{eq:allloss}\\
  &=t_1-4\sum_{i<m}\int_0^{z_i} f_i(y) R(y,t_i-t_{i+1})\dd y . \label{eq:tel}
\end{align}
To see the second equality, give every remaining case the next increment.
Its expected gain in positive part adds to the gain from all subsequent
increments by conditioning. The initial gain from using every increment is
$4\int_0^\infty R(y,t_1)\dd y=t_1$. Subtract the gains actually used.
The two expressions agree even at arbitrary trial cutoffs.

The constant in Theorem~\ref{thm:all} is
\begin{equation}\label{eq:star}
 M_*(\eta)=\sup_{\mathbf u}{\cal L}(\eta;\mathbf u),\qquad
 \boxed{\displaystyle \eta_*=\inf\{\eta\ge0:M_*(\eta)\le1\}.}
\end{equation}
Only finite grids occur in this supremum.

\subsection{Why these are necessary tests}
Use the Gaussian bands of Theorem~\ref{thm:bands} with residuals $D_Ht_i$ and
allowances $4r(u_i)\sqrt{h\delta}$. Rescale the margin by $U=\sqrt{D_H}y$.
Divide the active density under $Q$, evaluated in the original coordinate,
by $h$. Initially it converges locally uniformly to one. Each increment in
the new coordinate has variance $t_i-t_{i+1}$ and drift tending to zero.
The retained mass in units of $h\sqrt{D_H}$ tends to $2r(u_i)$. Strict
increase of each band integral and convolution now give \eqref{eq:unitbands}
inductively, including convergence of every width.

At a positive scaled margin $y$, the conditional loss in $Q$ likelihood units
is the expectation of $(1-e^{U_*})_+$, where $U_*$ is the full margin.
After division by $\sqrt{D_H}$ it tends to $R(y,t_i)$. The other side gives
the same integrated loss by tilted reflection and cancels the prior factor
$1/2$. The bound $1-e^{-w}\le w$ for $w\ge0$ gives an integrable Gaussian
tail in $y$ for each fixed grid. Active densities are bounded by the corresponding
unconditional ones. Since $hD_H/\delta=4$, the gap divided by $\delta$ tends
to \eqref{eq:allloss}. This argument permits converging lists of times with
distinct limits and assigned half-masses converging to a strictly decreasing
list ending at zero. In particular it gives continuity in $\eta$ for a fixed
grid. The two comparisons of Theorem~\ref{thm:bands} shift $\eta$ by
$-\tfrac12\log(1\mp\epsilon)$. Letting $\epsilon$ decrease to zero proves the
necessary inequality ${\cal L}(\eta;\mathbf u)\le1$ on each grid.

Several comparisons survive this limit. Adding a deadline can only raise
the minimum loss. Allowing a later deadline or more survivors can only
lower it. These statements follow first in the finite Gaussian problem,
then for the rescaled losses, allowing times and masses to be specified
separately. Rescaling $y$ by $e^{-v}$ when increasing $\eta$ by $v$ pulls
$e^{-2v}$ out of the loss and increases the assigned half-masses by $e^v$.
Consequently, both grid by grid and at the supremum,
\begin{equation}\label{eq:improve}
 M_*(\eta+v)\le e^{-2v}M_*(\eta)\quad(v>0).
\end{equation}
A single strictly positive saving and the hard endpoint give loss strictly
above one at $\eta=0$ by \eqref{eq:twoloss}. Continuity on that grid proves
$\eta_*>0$.

\subsection{Controlling arbitrarily early deadlines}\label{sec:round}
Use a regular grid with step $\Delta$ through $U=N\Delta\ge10$ and denote
its loss by $L_{\Delta,U}(\eta)$. For $\eta>0$ put $c_\eta=e^{2\eta}-1$. Then
\begin{equation}\label{eq:round}
 L_{\Delta,U}(\eta)\le M_*(\eta),\qquad
 M_*(\eta+\Delta)\le L_{\Delta,U}(\eta)+
 \frac{e^{-2\eta-3c_\eta(U+\Delta)/2}}{1-e^{-3c_\eta\Delta/2}}.
\end{equation}
Round each requested saving \emph{down} to a grid point and give the rounded
grid the smaller extra price $\eta$. Its deadline is no later, and its permitted
overrun probability is no larger. Fill the grid up to the largest required
point or $U$, whichever is greater.

Above $U$ retain a band of width $r(u)$ on each side, ignoring past
selection. As the density is at most one, this respects the allowance.
The extra loss at that stage is at most
\[
 4e^{2(u-\eta)} H(e^\eta a(u))
 \le e^{-2\eta-c_\eta a(u)^2/2}\le e^{-2\eta-3c_\eta u/2}.
\]
The first inequality follows by translation in the positive integral for
$H$. For the last, $a(u)^2\ge3u$ for $u\ge10$. Indeed for $z>0$,
\[
 H(z)=\frac{\varphi(z)}{2z^3}\int_0^\infty w^2e^{-w-w^2/(2z^2)}\dd w
 \ \ge\ \frac{\varphi(z)}{z^3}(1-6/z^2).
\]
At $z=\sqrt{3u}$ the resulting lower bound on $4e^{2u}H(z)$ is
$4e^{u/2}(1-2/u)/[\sqrt{2\pi}(3u)^{3/2}]$, increasing from a value above
one at ten. On the remaining finite grid use the original cutoffs unchanged.
All active densities only decrease. This proves \eqref{eq:round} by summation.
In particular $M_*(\eta)<\infty$ for every $\eta>0$ by using a smaller slack
and step in \eqref{eq:round}. Equation~\eqref{eq:improve} gives $\eta_*<\infty$.

\subsection{Attaining all the deadlines and the optimal mean}\label{sec:achieve}
We give the construction, also proving the joint mean and maximum assertion
of Theorem~\ref{thm:time}. First consider the allowances with
$r_x(p)=p/(4\sqrt{h\delta})$ above a specified $g_x\uparrow\infty$, where
$g_x\le x$. Use the schedule of Proposition~\ref{prop:save} with any
$a>A$ close to $A$. For price $s$ put
\[
 d=a e^{-2s},\quad \ell=\log(hd/\delta),\quad
 z(s)=\sqrt{2d(\ell+3\log\ell)} .
\]
Stop and decide by the saved sign if $|U_s|\ge z(s)$. For this early part set
\[
 \ell_{\min}=\inf_{g_x\le r_x(p),\ p\le p_0}\log(h d_p/\delta),\quad
 \ell_{\rm end}=\left\lfloor\min(\log x,\sqrt{\ell_{\min}})\right\rfloor,
 \qquad s_0=\tfrac12\log(2ax)-\log\log x .
\]
Here $d_p$ is the individual residual in \eqref{eq:hp}. We have
$\ell_{\min}\to\infty$ since $z_0(p)$ is bounded below by a positive multiple
of $p$, so bounded $d_p/\delta$ would force $H(z_0(p)/\sqrt{d_p})\to0$.
Start at $s_0$ and decrease $\ell$ to $\ell_{\rm end}$. Split each unit
interval $[j,j+1]$ in $\ell$ into $j$ equal parts, keeping the two endpoints
of the entire range. The maximum price step vanishes. Allow a final jump to
a hard price $b_H+O(1)$.

On this early grid $d=o(1)$. The unconditional excess on the stopping
region of a potential checkpoint is at most
\[
 K d e^{-z(s)^2/(2d)}\ \le\ K'\delta\ell^{-3}.
\]
Indeed in \eqref{eq:bandloss} bound the Gaussian factor at a positive shift
$z/\sqrt d$ by $e^{-z^2/(2d)}$ times the unshifted factor, and use
$2\sinh(\sqrt d\,y/2)/\sqrt d\le y e^{y/2}$. Conditional on the graph and
the independent measurement noise, the excess over the full Bayes action
is nonnegative under the mixture. Restricting to actual survivors can only
decrease this bound. The total early loss is at most
$O(\delta\sum_{j\ge\ell_{\rm end}}(j+1)j^{-3})=o(\delta)$.

For the mean, upper bound the probability of continuing at each checkpoint
by its unconditional band probability. Prices at reached checkpoints converge
to their nominal values, with the deterministic cap controlling exceptions.
The contribution from the last jump is
$O((1+\ell_{\rm end})\sqrt{\delta e^{\ell_{\rm end}}\ell_{\rm end}})=o(1)$.
On the fine grid replace the normal law at variance $I-d$ by the full one.
The $L^1$ norm of its variance derivative is bounded near $I$, giving integrated
error $O(\sum d\,\Delta s)=O(ae^{-2s_0})=o(1)$. For large $x$,
\[
 z(s)\le e^{H_x-s},\qquad H_x=\tfrac12\log(2a(x+3\log x)).
\]
The left sum for the decreasing full band probability differs from its
integral by at most the maximum step. Extending to infinity bounds either
mean by
\[
 \E\max\{s_0,H_x-\log|N(-I/2,I)|\}+o(1)
 =\tfrac12\log(2ax)-m_*+o(1).
\]
Here $H_x-s_0\to\infty$ and the logarithm is integrable. Ending this rule
alone at $b_H+\alpha$, $a/A<e^\alpha$, incurs final loss at most
$((a/A)e^{-2\alpha}+o(1))\delta$. An arbitrarily small extra price slack
covers the actual cap. Sending $\alpha$ to zero slowly gives jointly optimal
mean and hard price.

For every $r_x(p)\ge g_x$ in the prescribed range, write
$\ell_p=\log(h d_p/\delta)$. Then $z_0(p)/\sqrt{d_p}\sim\sqrt{2\ell_p}$
uniformly. Take the first grid price at least
$b(p)+\tfrac12\log(a/A)+\beta$ with fixed $\beta>0$. It lies on the fine
grid eventually, since $b(p_0)\ge\tfrac12\log x-O(1)$ and
$\ell_p-2\beta-o(1)>\ell_{\rm end}$. Its residual is
$d_p e^{-2\beta+o(1)}$, so $z(s)/z_0(p)=e^{-\beta}+o(1)$ uniformly.
The actual absolute $p$ quantile at $I-d$ is $z_0(p)(1+o(1))$ by
Section~\ref{sec:transition}. Thus the probability of continuing is at most
$p$ under either law. Every physical checkpoint fits within arbitrarily
small positive price slack with probability tending to one at fixed $x$.
The continuum of constraints here uses only that finite list.

Finally fix $\eta_*<\eta_1<\eta_2<\eta$. We have $M_*(\eta_1)<1$ by
\eqref{eq:improve}. For fixed $R_0$ choose a finite grid in savings from
zero through $r^{-1}(R_0)$ with mesh less than $(\eta-\eta_2)/3$.
Use its nested Gaussian bands with residuals $D_H e^{2u-2\eta_1}$.
They are available at potential prices $b_H-u+\eta_1+\tfrac12\log(a/A)$.
Choose $a$ close enough to $A$ to leave positive physical slack below
$b_H-u+\eta_2$. Impose the actual cap at $b_H+\eta_2$. For
$r_x(p)\le R_0$ use the next smaller grid saving, hence a smaller allowance.
Uniform convergence on this compact interval gives every required price
inequality at excess $\eta$. The gap is at most $(M_*(\eta_1)+o(1))\delta$.

Increase $R_0$ sufficiently slowly with $x$ by successive fixed grids, with
$R_0\le x$. Use it as $g_x$ for the early part. Merge both finite lists
in price order on the \emph{same} schedule. Stop at the first decision of
either rule. The later rule uses its prescribed bands even if the other rule
has removed some cases. Earlier stopping decreases all overrun probabilities,
and adds at most the unconditional $o(\delta)$ early loss. The mean bound
continues to hold, since the last possible jump changed by only a bounded
amount. Choose $a\downarrow A$ sufficiently slowly. This proves
Theorem~\ref{thm:all} without a passage to a continuous optimal stopping rule.

%% file: discussion.tex
\section{Scale, checks and limitations}
For the example in Section 1 with $\phi=1/2$, the first differing coefficient
is at $j=3$. Its entire contrast satisfies
$d_j^2=2c^{2j}(1/4-2^{-j})^2/[(j+1)^2j!]$ for $j\ge3$. The table evaluates
the limiting offsets for this pair. Add $\tfrac12\log x$ to the first
four columns of prices and $x/2$ to the last. A percentile is the
corresponding quantile of the reading cost, so the 95th percentile
allows $p=0.05$.
\[
\begin{array}{rrrrrr}
 \toprule
 c & \text{Mean}&\text{Median}&\text{95th}&\text{99th}&\text{Maximum}\\
 \midrule
 1&1.99344&1.75206&4.12754&5.73761&-2.05746\\
 2&2.14247&1.90106&4.27653&5.88660&-0.57187\\
 \bottomrule
\end{array}
\]
These values use terms through $j=100$ and numerical normal integration.
The constants can matter for interpreting the asymptotics. At $c=1$,
$I\approx0.0004684$, so the full graph gives success only about $0.5043$.
A gap target larger than that advantage requires no readings at all.

\paragraph{Using the schedule.}
Choose a finite list of prices for the specified pair. The same
observations have two uses. For allocation keep the original pilot signs
and relative precision offsets unchanged throughout. For inference update the current
posterior signs after each exit. Compute the two predicted motif scores
and their predictable variances at each update, saving the margin at the
first crossing of each desired variance. The record used for a later
decision may thus contain additional exits that were deliberately ignored
in an earlier decision. At each budget checkpoint, compare the saved
absolute margin with the band computed for the remaining population.
The global procedure stops on crossing a decision boundary or reaching
the cap. This use of evidence does not require a new allocation of effort
after each continuation.

\paragraph{A finite check on repeated visits.}
Take independent signs on four vertices and the sum of wedge products
minus $1.75$ times the sum of square products. For eight binary replies
let the observer revisit links, using both previous signs and the predicted
score to choose locations. The reply agrees with the true sign with
probability $0.70$ or $0.85$ according to the previous string. Append six
exact reveals and enumerate all $16{,}384$ leaves. The terminal predictable
variance ranges from $3.1231$ to $69.6964$ and averages $21.1875$, the
full variance. Equation~\eqref{eq:update} holds within $2\cdot10^{-12}$
in this calculation. Omitting the old posterior mean produces an error
above $0.1$ at some node. This finite check exposes the correction term
and the variability of the clock. Concentration at large size uses the
motif proof.

\paragraph{What changes the problem.}
The hard-price comparison resolves a leading coefficient at high precision.
At low price the supporting-tangent proof need not give the optimal layout.
The physical count does not price computation of all the posterior
polynomials. The constructions rely on a clean graph, independent errors,
and a known pair of mechanisms. Delayed oscillator readings, supplied
degrees, a new graph at each reading or unknown nuisance parameters change
the likelihood calculation. The arbitrarily fine grids used to define
the constant are taken after the graph limit. No finite-size error bar
for the original growth experiment follows from the numerical enclosure.

\section*{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The author chose the problems and directed the research and review process. OpenAI Codex generated much of the mathematics, text and software for this paper. Anthropic Claude Code reviewed an earlier version. The computational checks cover selected examples and the numerical enclosure in Appendix A. Review of this revision remains incomplete.

The author decides whether to circulate the work. This document is a proof candidate pending external mathematical review.\par}

%% file: enclosure.tex
\section{Numerical enclosure of the common extra price}\label{sec:balls}
We give the error analysis for the executable calculation in
\texttt{enclose.py}. It uses Python-FLINT real balls for bounds on functions,
nodes and weights \cite{flint,arb}. The argument also has to cover integration
error, approximate cutoffs, intermediate density error and the infinite
range of savings. The enclosure is conditional on the real ball operations
honoring their inclusion guarantees.

\paragraph{Work in units of the remaining standard deviation.}
Take nominal savings $u_i=10,10-\Delta,\ldots,\Delta,0$ in that order.
Set $a=e^{-\Delta}$, $s=\sqrt{1-a^2}$, $t_i=e^{2(u_i-\eta)}$. For each
positive saving choose a positive binary rational width $z_i$ in units
of $\sqrt{t_i}$. Put $F_i(x)=f_i(\sqrt{t_i}\,x)$ with $F_1=1$. Then
\[
 F_{i+1}(y)=\int_0^{z_i} F_i(x)
 \big[\varphi_{s^2}(x-ay)+\varphi_{s^2}(x+ay)\big]\dd x .
\]
The retained half-mass is $\sqrt{t_i}B_i$ with $B_i=\int_0^{z_i}F_i(x)\dd x$.
By \eqref{eq:tel} the loss of this trial rule is exactly
\[
 L_{\rm tr}=t_1-4\sum_{u_i>0}t_i\int_0^{z_i}F_i(x)R(x,s^2)\dd x .
\]
The last increment ends at zero saving. Its gain is included.

\paragraph{Turn cutoff errors into price errors.}
For $\xi=10^{-7}$ the calculation requires
\begin{equation}\label{eq:jitter}
 4e^{2(u_i-\xi)}H(e^{\xi-\eta}B_i)<1
       <4e^{2(u_i+\xi)}H(e^{-\xi-\eta}B_i).
\end{equation}
By monotonicity, $\sqrt{t_i}B_i=r(\bar u_i)$ at a saving with
$|\bar u_i-u_i|<\xi$. These actual half-masses decrease strictly since
$2\xi<\Delta$. The endpoint has saving exactly zero. By the band comparison
the trial widths are optimal for the actual masses at the nominal times.
The corresponding price excesses are $\eta+\bar u_i-u_i$. Thus the loss on
the perturbed grid at common excess $\eta+\xi$ is at most $L_{\rm tr}$, and
at $\eta-\xi$ is at least $L_{\rm tr}$. No conditioning estimate for a
sequence of inverse distribution functions is needed.

\paragraph{Bound each quadrature.}
On $[0,z]$ take the ellipse $x=z/2+z(w+w^{-1})/4$ for
$|w|=e^\ell$, $\ell=\operatorname{asinh}(14s/z)$. Its imaginary half-height
is $Y=7s$, and $|\operatorname{Re}x|\le z+Y$. For $0.04<s<1$ and $0<z<12$
the three integrands above are entire and bounded on it by $64e^{49}$.
Indeed $|F_i(x)|\le e^{Y^2/(2s^2)}$ by the previous real truncated density
being at most one and $a\le1$. The pair of kernels at real output $y$
is bounded by $2e^{Y^2/(2s^2)}/(\sqrt{2\pi}s)$. Finally
$R(x,s^2)=\int_0^\infty v\varphi_{s^2}(x+v)\dd v$ extends by domination on
compact sets and has modulus at most
$(s+|\operatorname{Re}x|)e^{Y^2/(2s^2)}$.

For $N$ Legendre nodes the absolute integration error is at most
\[
 \frac{4z\cdot64\,\exp(49-2N\ell)}{1-e^{-\ell}} .
\]
The Laurent coefficients at indices $\pm j$ are bounded by
$64e^{49-j\ell}$ by the circle bound and inversion symmetry. Pairing
indices up through $2N-1$ gives a polynomial in $x$ of degree at most
$2N-1$, integrated exactly by Gauss quadrature. This follows by division
by the Legendre polynomial and orthogonality. The weights are positive
by exactness on squared Lagrange basis polynomials and sum to $z$.
Both the integral and weighted sum of the tail are bounded by $z$ times
the sum of the omitted coefficient bounds, as asserted.

Each interval must pass this bound at $10^{-26}$. Transfer only to the
nodes needed next. Omit a kernel term only if its argument has absolute
value greater than $13s$. Sorted endpoint comparisons verify this for both
kernels. The sum of absolute quadrature masses is checked below 20 at each
step, so omissions cost at most $40e^{-169/2}/(\sqrt{2\pi}s)<10^{-28}$
per node. Add a radius of at least $10^{-24}$ to each transfer, mass and
gain integral. Previous errors remain in the input node enclosures by
interval evaluation. Ordinary floating point proposes cutoffs, node counts
and ranges of summands. All acceptance inequalities use balls.

\paragraph{Cover the remaining deadlines.}
Set $v=\eta+\xi$ and append savings $10+j\Delta$ for all positive integers
$j$. The maximal spacing is at most $\Delta+2\xi$. By the rounding argument
of Section~\ref{sec:round},
\[
 M_*(\eta-\xi)\ge L_{\rm tr},\qquad
 M_*(v+\Delta+2\xi)\le L_{\rm tr}+E,\qquad
 E=\frac{e^{-2v-3c_v(10+\Delta)/2}}{1-e^{-3c_v\Delta/2}} .
\]
Applying \eqref{eq:improve} gives the two endpoints
\[
 \eta-\xi+\min(0,\tfrac12\log L_{\rm tr})\ \le\ \eta_*
 \ \le\ v+\Delta+2\xi+\max(0,\tfrac12\log(L_{\rm tr}+E)).
\]
A smaller price than the left side forces loss strictly above one.
The right side suffices by decreasing the upper loss bound to at most one.

At $\Delta=1/1200$ and $\eta=0.37395$, the 112-bit calculation uses
12,000 positive-saving intervals and at most 864 nodes per interval.
It gives $|L_{\rm tr}-0.999924095488|<10^{-12}$ and
$E<0.000019231$, yielding $0.3739119<\eta_*<0.3747837$.
For a control, at one positive saving $0.5$ and excess $0.25$ the two-price
formula at the actual retained mass and the telescoped loss agree
within $10^{-20}$. Both are approximately $0.79429186756366077$. Reducing the mass by one
part in a thousand must fail \eqref{eq:jitter}. These checks concern the
limiting decision problem. They supply no graph size at which the price
conversion is accurate.